\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=27mm,top=25mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{24,67,91}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Characterizing relative entropy by invariance under likelihood tilts},pdfauthor={Etsuo Kato}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Characterizing relative entropy by\\[3pt] invariance under likelihood tilts\par}
\vspace{10pt}
{\large Etsuo Kato\par}
\end{center}
\begin{abstract}

Fix three sites and an interior mean. A rule minimizes a finite convex $f$-divergence on the positive mean slice and fixes feasible inputs. We prove that invariance at every positive reference under a single nonzero exponential tilt forces the divergence to be a nonnegative multiple of relative entropy. We assume no differentiability of the generator, uniqueness of minimizers or regularity of the selection. For tests starting only at feasible inputs, we classify all additive subgroups of tilt parameters. If the mean equals the middle site or the adjacent spacings have rational ratio, precisely the dense subgroups identify relative entropy up to nonnegative scale. In all other cases a finite interval test decides each lattice. All sufficiently fine lattices then identify, and at one exceptional mean on each side every nonzero lattice identifies. We also give reductions for measurable partitions and finite affine constraints.
\par\medskip\noindent\textbf{Keywords} --- likelihood tilt, information projection, posterior regularization, relative entropy.\\
\textbf{MSC 2020} --- 94A17, 62B10.
\end{abstract}
\section{A rule on a fixed slice}

Posterior regularization constrains a fitted latent law \cite{G}. Variational methods also allow the divergence and the family of candidate laws to vary \cite{W,KJD}. Suppose the fit has a prescribed mean. Adding a multiple of the statistic to the log likelihood changes the KL objective by a constant on the feasible set. We ask how many such changes one must test to infer the objective from the fitted laws.

\subsection*{Setup}

Write $\Delta_n^\circ$ for the strictly positive probability vectors on $n$ coordinates. For a finite convex $f:(0,\infty)\to\mathbb R$ with $f(1)=0$, set
\[
D_f(w\Vert p)=\sum_i p_i f(w_i/p_i),\qquad
D_{\mathrm{KL}}(w\Vert p)=\sum_i w_i\log(w_i/p_i).
\]
All logarithms are natural. We optimize over positive vectors. When using a closure to prove existence we set $f(0)=\lim_{u\downarrow0}f(u)\in\mathbb R\cup\{+\infty\}$.

Index three sites by $-,0,+$. Fix $s=(-a,0,b)$, $a,b>0$, and $-a<m<b$. Define the slice and the tilt by
\[
\mathcal L=\{q\in\Delta_3^\circ:q\cdot s=m\},\qquad
(T_g p)_i=p_i e^{g s_i}/Z_g(p),\qquad Z_g(p)=\sum_jp_j e^{g s_j}.
\]
The maps satisfy $T_gT_h=T_{g+h}$. The tilted mean increases from $-a$ to $b$ with derivative equal to the strictly positive tilted variance. Thus $P(p)=T_{\gamma(p)}p$ reaches the slice at a unique parameter $\gamma(p)$, continuous by the implicit function theorem. For $w\in\mathcal L$, affinity of $\log(P(p)/p)$ in $s$ gives the projection identity \cite{C}
\[
D_{\mathrm{KL}}(w\Vert p)=D_{\mathrm{KL}}(w\Vert P(p))+D_{\mathrm{KL}}(P(p)\Vert p).
\]
In particular $P(T_gq)=q$ for feasible $q$.

At each tested reference $p$ we assume a fit $R(p)=(R_-,R_0,R_+)$ satisfying
\[
R(p)\in\arg\min_{w\in\mathcal L}D_f(w\Vert p). \tag{1}
\]
The generator is common to all tests. Ties may be resolved arbitrarily. Existence on the open slice is an assumption only where (1) is imposed. An \textbf{anchored test} with parameter $g$ requires
\[
R(T_gq)=q\qquad(q\in\mathcal L). \tag{2}
\]
Equivalently, with a suitable selection, each anchor minimizes at its tilted reference. A \textbf{global test} requires a rule satisfying (1) on the entire positive simplex, fixing every feasible law, and satisfying $R(T_\delta p)=R(p)$ for every $p$ and each specified step $\delta$.

\subsection*{Relation to earlier work}

Shore and Johnson \cite{SJ} and Csiszár \cite{C91} study axioms for inference across constraints. Bissiri and Walker \cite{BW} study coherence of sequential updates with loss. Vecer \cite{V} studies compatibility of martingale measures under changes of numeraire. Here the constraint stays fixed and the fitted law itself must remain unchanged. Bec, Le Corre and Garivier \cite{BLG} study moment matching for projections onto families associated with smooth generators. Our minimization varies the first argument on a line segment independent of $f$.

Trésor, van de Laar and de Vries \cite[pp. 11–12, (4.9), (4.14)]{TVV} impose consistency across presentations of information. Write $\zeta$ for their positive measurable weight and $\mathcal T$ for their inference operator. For every such weight, Axiom I5 requires the transformed operator $\mathcal T^\zeta(I)=\mathcal T(\zeta^{-1}\cdot I)$ to satisfy I1–I4 with priors that may change under the transformation. Remark 4.8 of \cite{TVV} notes that invariance under reformulation determines the relations among priors. I5 also requires the quotient operators for different weights to agree on common admissible information. Under the hypotheses of \cite[Theorem 5.31]{TVV}, their common minimizer on the intersection of the corresponding unit fibres serves as the prior of the operator induced on that intersection \cite[(5.19)]{TVV}. Theorem 4.9(iii) of \cite{TVV} states a KL representation under I1–I5 for an expressive, continuous family coherent with finite discretisations. In their convention the generator $-\log x$ is applied to the reference-to-candidate ratio and integrated against the candidate \cite[(4.7), (A.10)]{TVV}. This gives the same KL orientation as $f(x)=x\log x$ here.

Our Theorem 3 starts with a common finite convex generator and tests a single selection of minimizers on one fixed slice as the reference varies. I5 does not state this test. Conversely, our hypotheses specify no inference operator on other information sets. Section 4.6 distinguishes the test from a related affine identity in the proof of \cite[Theorem A.8]{TVV}. We use no representation result from \cite{TVV}.

In the same three-site setting, Kato \cite{I1} asks which information costs and linear rewards rationalize observed choices as the prior varies. Here the objective contains only the divergence, and we ask which changes of the prior suffice for identification.

The dense-test implication below is a direct consequence of \cite[Theorem 1 and Corollary 3]{H}. Section 3 classifies the subgroups by analyzing increments of the log-scale derivative on expanding intervals. The equations resemble harmonic equations for random walks \cite{BDM}, but their domains depend on the step. Section 4 uses the extra information from infeasible starting points to prove the single-step theorem. Sections 5 and 6 give reductions to the three-site experiment.

\section{One-sided tests and global invariance}

We recall the precise input from \cite{H}. For $0\le m<b$ put $d=1-m/b$ and $\xi(q)=(a+b)q_-/b$. For any fixed $0<\tau_0\le d$, let
\[
\mathcal P_{\tau_0}=\{p\in\Delta_3^\circ:p\cdot s<m,\ \xi(P(p))<\tau_0\}.
\]
Under the hypotheses on $f$ above, optimality of $P(p)$ for $D_f$ at every positive $p$, optimality throughout $\mathcal P_{\tau_0}$, and the formula
\[
f(u)=cu\log u+A(u-1),\qquad c\ge0,\quad A\in\mathbb R \tag{3}
\]
are equivalent \cite[Theorem 1]{H}. Any dense subset of $\mathcal P_{\tau_0}$ suffices \cite[Corollary 3]{H}. Since $q_0=d-\xi(q)>0$, taking $\tau_0=d$ removes the restriction on the projected point.

\par\smallskip\noindent \textbf{Theorem 1.} Suppose (1) and (2) hold for all parameters in a set $S$. For $m>0$ assume $S\cap(-\infty,0)$ is dense in $(-\infty,0)$. For $m<0$ use $S\cap(0,\infty)$ dense in $(0,\infty)$. For $m=0$ either condition suffices. Then (3) holds. If one tested minimum is unique then $c>0$ and every minimizing selection agrees with $P$ wherever defined.

\par\smallskip\noindent \textbf{Proof.} The map $(g,q)\mapsto T_gq$ is a homeomorphism onto $\Delta_3^\circ$ with inverse $p\mapsto(-\gamma(p),P(p))$. For $m\ge0$ the negative half-line times the slice maps onto $\mathcal P_d$. The tested references there are dense and their prescribed fits are $P(p)$. Apply \cite[Corollary 3]{H}. Reversing the coordinate order and negating the statistic exchanges $a,b$, replaces $m$ by $-m$ and reverses tilt signs.

Finally (3) gives $D_f=cD_{\mathrm{KL}}$. For $c=0$ the entire slice minimizes, and for $c>0$ the projection identity gives uniqueness. \qed

Global invariance extends by inversion and composition to the integer span of the tested steps. Feasible-input preservation gives (2) on this subgroup. For two nonzero steps of irrational ratio, the pigeonhole principle gives integer linear combinations with arbitrarily small positive values. For each such value $\varepsilon$, every real number lies within $\varepsilon/2$ of an integer multiple of $\varepsilon$. Hence the subgroup is dense. Theorem 1 therefore applies. Section 4 shows why one nonzero global step already suffices.

The side matters. For $m>0$, even all $g\ge0$ fail by \cite[Proposition 4]{H}, since they give precisely the references of mean at least $m$. At the other extreme, any nondegenerate interval of global steps generates $\mathbb R$ by differences and sums. Then taking the step $\gamma(p)$ gives $R=P$ even without (1). A proper dense subgroup alone cannot do this for an arbitrary rule, which may vary between cosets in the tilt coordinate. Observing just $R_0$ suffices for the global comparisons because normalization and the mean determine the two remaining masses.

Anchored tests at generators cannot be iterated from an infeasible input. Indeed for any finite list of anchored steps all tested ratios $q_i/(T_gq)_i$ are uniformly bounded above by $\max_g e^{|g|(a+b)}$. For $K$ larger than this bound, adding $(u-K)_+^2$ to $u\log u$ preserves every tested minimum, as in \cite[Proposition 4]{H}. Thus even generators of a dense subgroup can pass individually as anchored tests without identifying KL.

\section{Classification of anchored tests}

We say that tests \textbf{identify KL} if every admissible generator passing them satisfies (3). Every such generator admits the selection $P$. By reflection we take $0\le m<b$ throughout Sections 3 and 4. For $m<0$ interchange $a,b$ and replace $m$ by $-m$. Write
\[
\begin{gathered}
\lambda=\frac b{a+b},\quad \rho=\frac a{a+b},\quad
r=m/b,\quad d=1-r,\quad U=\lambda d,\quad C=1-U,
\\[2pt]
q(t)=(\lambda t,d-t,r+\rho t),\quad 0<t<d.
\end{gathered}
\]
This parametrizes the whole slice. For $h>0$ put $\alpha=ah,\ \beta=bh,\ D=\alpha+\beta$. Define
\[
\begin{gathered}\begin{aligned}
L_k&=d e^{-k\alpha}+r e^{-kD}, & U_k&=U+C e^{-kD},\\
L'_k&=r+d e^{-k\beta}, & C_k&=C+U e^{-kD},
\end{aligned}\\
V_h=(0,d)\cap\bigcup_{k\ge1}\big((L_k,U_k)\cup(L'_k,C_k)\big).
\end{gathered} \tag{4}
\]

\par\smallskip\noindent \textbf{Theorem 2 (anchored classification).} Test (2) on an additive subgroup $G$.

\begin{enumerate}
\item Dense subgroups identify KL. The zero subgroup never does.
\item If $m=0$ or $a/b$ is rational, no nonzero lattice identifies KL.
\item If $m>0$ and $a/b$ is irrational, the lattice $h\mathbb Z$ identifies KL exactly when $V_h$ is dense in $(0,d)$.
\end{enumerate}

In case 3 all sufficiently small $h>0$ identify. Still assuming irrational spacing ratio, every $h>0$ identifies at $m=b^2/(a+2b)$ and, by reflection, at $m=-a^2/(b+2a)$. At all other nonzero means sufficiently large $h$ fail. All failures admit smooth strictly convex witnesses with a unique positive fit at every positive reference.

The proof occupies Sections 3.1–3.3. We first explain how to use the criterion in case 3.

\par\smallskip\noindent \textbf{Finite test.} Choose any $N$ with $L_N<U$ and $L'_N<C$. Such an $N$ exists since $L_k\downarrow0$ and $L'_k\downarrow r<C$. The intervals for $k\ge N$ have union $(0,U_N)\cup(r,C_N)$ before intersection with $(0,d)$, since every interval in the first family contains $U$ and every interval in the second contains $C$. The union is now finite, so its closure is the union of the individual closures. Thus one need only check whether the closures of these two intervals and the $2(N-1)$ earlier intervals cover $[0,d]$. Touching endpoints suffice.

\par\smallskip\noindent \textbf{Example.} Take $a=1$, $b=\sqrt2$, $m=0.3$. For $h=0.01$, $U_{20}>d$, $L_{64}<U$ and $U_{k+1}>L_k$ for $20\le k<64$. Thus the first family alone covers $(0,d)$. For $h=0.1$, both lower endpoints at $k=2$ exceed $0.775$, and both upper endpoints at $k=3$ are below $0.763$. Since $d>0.775$, the interval $(0.763,0.775)$ lies in $(0,d)$ and is missed by monotonicity of all four endpoint sequences. We checked these comparisons by interval arithmetic (mpmath 1.3.0, 40 decimal digits) and by rational bounds. For the latter, enclose $\sqrt2$ between $1.414213562373$ and $1.414213562374$ and bound $e^{-x}$ for $x\ge0$ by its Taylor polynomials at zero of degrees 19 (below) and 20 (above).

\subsection{Ratios and counterexamples}

For $p=T_gq$ the tested ratios are
\[
\varrho_i=q_i/p_i=\sum_jq_j e^{g(s_j-s_i)}.
\]
For $g\ne0$ the derivative of each ratio in $t$ is
\[
e^{-gs_i}\big(\lambda e^{-ag}+\rho e^{bg}-1\big)>0
\]
by strict convexity and $-a\lambda+b\rho=0$. The endpoint laws are $(0,d,r)$ and $(U,0,C)$. At $g=-kh$, $k\ge1$, the left ratio ranges over $(L_k,U_k)$, the middle one exceeds $d$, and the right one exceeds one. At $g=kh$ the right ratio ranges over $(L'_k,C_k)$ and both others exceed one. This proves that (4) lists precisely the ratios observed below $d$.

If $V_h$ misses an open interval $W\subset(0,d)$, take nonzero $\psi\in C_c^\infty(W)$, following the perturbation principle of \cite[Proposition 4]{H}. For $m=0$ one can always take
\[
W=\left(\frac{\max(a,b)+\min(a,b)e^{-D}}{a+b},1\right).
\]
Alternatively, when $a/b$ is rational choose $\tau>0$ with $\alpha,\beta\in\tau\mathbb Z$ and set $\psi(z)=\sin(2\pi\log z/\tau)$. Then all three log ratios agree modulo $\tau$. This choice with any $\tau>0$ also works for $G=\{0\}$ since all tested ratios equal one.

In either construction let
\[
f(u)=\int_1^u [\log z+\eta\psi(z)]\,dz,\qquad
0<\eta\sup_z|z\psi'(z)|<1.
\]
Then $uf''(u)$ is positive and nonconstant. The three perturbation values agree at each test, so the gradient at $q$ lies in $\operatorname{span}\{\mathbf1,s\}$ and the minimum is unique. At arbitrary positive references the objective extends continuously to the closed segment. Its derivative from either endpoint toward a positive feasible law is $-\infty$ since $f'(0+)=-\infty$. Hence the minimum is interior, and Jensen gives feasible-input preservation.

\subsection{What a lattice forces on the derivative}

The next lemma applies to both rational and irrational spacings and will also be used for global tests. Set $F(x)=f'_+(e^x)$, a nondecreasing right-continuous function.

\par\smallskip\noindent \textbf{Lemma 2.1.} If all anchored tests on $h\mathbb Z$ hold, there exist $c\ge0$ and a bounded right-continuous function $H$ with periods $\alpha,\beta$ such that
\[
F(x)=M(x):=cx+H(x)
\quad\text{if } x<\log U\ \text{or}\ x>\log d. \tag{5}
\]
The extension $M$ is nondecreasing on the whole line.

\par\smallskip\noindent \textbf{Proof.} For $g=-kh$ write $z=\log Z_g(q(t))$. With the reference held fixed at $T_gq(t)$, stationarity along $q'(t)=(\lambda,-1,\rho)$ gives
\[
F(z)=\lambda F(z-k\alpha)+\rho F(z+k\beta),
\quad \log(d+r e^{-k\beta})<z<\log(U e^{k\alpha}+C e^{-k\beta}). \tag{6}
\]
At first this holds off a countable set, since the three ratios vary strictly and a finite convex function is differentiable except at countably many points. Taking limits from the right proves it everywhere on the open interval. For $g=kh$ the same argument gives
\[
F(z)=\lambda F(z+k\alpha)+\rho F(z-k\beta),
\quad z-k\beta\in(\log L'_k,\log C_k). \tag{7}
\]

Write $\Delta_v F(x)=F(x+v)-F(x)$ and $E=\Delta_D F$. Compare (6) at $(k,z)$ and $(k+1,z+\alpha)$ when $0<z<k\alpha+\log U$. Both lower bounds are nonpositive and both upper bounds exceed the respective arguments. The leftmost arguments coincide, giving
\[
\Delta_\alpha F(z)=\rho E(z+k\beta).
\]
Replacing $k$ by $k+1$ at the same $z$ shows $E(X+\beta)=E(X)$ for all sufficiently large $X$. Indeed choose an integer $(X-\log U)/D<k<X/\beta$ and set $z=X-k\beta$. The length of this interval for $k$ tends to infinity with $X$. Let $\bar E$ be the $\beta$-periodic extension of this tail. For any fixed $z>0$ we may take $k$ sufficiently large in the comparison, so $\Delta_\alpha F(z)=\rho\bar E(z)$. On the tail,
\[
\Delta_\beta F(x+\alpha)=E(x)-\Delta_\alpha F(x)=\lambda\bar E(x).
\]
Since $\Delta_\beta\Delta_\alpha F=\rho\Delta_\beta\bar E=0$ there, applying $\Delta_\alpha$ to the last display gives $\lambda\Delta_\alpha\bar E(x)=0$ by commutation. This second period extends to the whole line by $\beta$-periodicity. Consequently $\Delta_\beta F(x)=\lambda\bar E(x)$ on the tail.

In fact $\bar E$ is constant even for rational spacings. For sufficiently large $x<y<x+\alpha$ use
\[
F(x+n\alpha)\le F(y+n\alpha)\le F(x+(n+1)\alpha).
\]
By periodicity $F(t+n\alpha)=F(t)+n\rho\bar E(t)$ for $t=x,y$. Dividing by $n$ and taking limits gives $\bar E(x)=\bar E(y)$. Such intervals cover the tail by overlaps, and periodicity gives global constancy. Put $c=\bar E/D\ge0$. Since $\rho D=\alpha$ and $\lambda D=\beta$, $F(x)-cx$ has both periods on the tail. Extend it by $\alpha$-periodicity to obtain $H$, bounded by local boundedness on one period. Translating two points together to the tail proves monotonicity of $M$.

For $y<\log U$ apply (6) at $z=y+k\alpha$ for large $k$. Both $z$ and $z+k\beta$ lie on the tail, and $M$ satisfies the same equation everywhere by periodicity and $\lambda\alpha=\rho\beta$. This proves $F(y)=M(y)$. For fixed $z>\log d$ take $k$ large in (6) so the two outer points are in the regions already proved. This gives (5). \qed

\subsection{Completion of Theorem 2}

If $a/b$ is irrational, right continuity and density of the group of periods make $H$ constant. For $e^y\in(L_k,U_k)$, equation (6) at $z=y+k\alpha$ has both other points above $\log d$. For $e^y\in(L'_k,C_k)$ use (7) at $z=y+k\beta$ in the same way. Hence $F=M$ on $\log V_h$. If $V_h$ is dense in $(0,d)$, right continuity gives equality below $\log d$ and also at $\log d$ by (5). Integrating $f'_+(u)=c\log u+H(0)$ gives (3) with $A=H(0)-c$. Together with Section 3.1 and Theorem 1 this exhausts the subgroups, since arbitrarily small positive elements imply density, and otherwise a nonzero subgroup has a least positive element by taking differences.

For the remaining assertions assume $0<m<b$ and $a/b$ irrational. At the exceptional mean $U=r$ and $C=d$, so the two tail intervals of the finite test cover $(0,d)$. For other means, either $C<d$ or $U<r$. In the first case $(\max\{U_1,C_1\},d)$ is eventually nonempty as $h$ grows, and in the second so is $(U_1,\min\{r,d\})$. Each is missed whenever nonempty.

Finally put $L(v)=de^{-av}+re^{-(a+b)v}$ and $J(v)=U+Ce^{-(a+b)v}$. Both decrease strictly from one and $L(v)<J(v)$ for $v>0$. For $U<y\le d<1$, the positive width $J^{-1}(y)-L^{-1}(y)$ is continuous and tends to infinity as $y\downarrow U$. Its minimum is positive. Any smaller positive $h$ places some $kh$ strictly between the inverse values for every such $y$. Points in $(0,U]$ are covered for large $k$. This proves the fine-lattice claim and completes the proof. \qed

\section{One global step}

\par\smallskip\noindent \textbf{Theorem 3.} Suppose (1) holds for every positive reference and $R$ fixes feasible laws. If for one $h\ne0$ we have $R(T_hp)=R(p)$ for every positive $p$, then (3) holds. For a nonaffine generator $R=P$ everywhere. Conversely each generator in (3) admits such a selection.

Thus a family of global tests identifies KL exactly when it contains a nonzero step. With only zero steps (or no steps), $f(u)=-\log u$ supplies a counterexample. Its objective is strictly convex and diverges at each endpoint. By Jensen its unique minimizer fixes feasible inputs. Since $uf''(u)=1/u$ is nonconstant, this generator does not satisfy (3).

\par\smallskip\noindent \textbf{Proof of Theorem 3 (Sections 4.1–4.5).} By invertibility take $h>0$. The global identity implies (2) on $h\mathbb Z$, so Lemma 2.1 applies. If $c=0$, the monotone periodic extension $M$ is constant and (5) traps $F$ at that constant everywhere. Assume $c>0$. We first show that $H$ is constant.

\subsection{A common displacement at several scales}

For a nondecreasing right-continuous function $N$ write $[N](x)=[N(x-),N(x)]$. This interval-valued graph is closed, by the one-sided bounds from monotonicity. Sums and scalar multiples of intervals below denote sets of all corresponding sums and multiples. For $R(p)=q(w)$ and $x_i=\log(q_i(w)/p_i)$, interior optimality means
\[
[F](x_0)\cap\big(\lambda[F](x_-)+\rho[F](x_+)\big)\ne\varnothing. \tag{8}
\]
Indeed $[F](x)=\partial f(e^x)$. With $p$ fixed the subgradient interval of the objective along the slice at $w$ is
\[
\lambda[F](x_-)+\rho[F](x_+)-[F](x_0).
\]
This follows by taking both one-sided derivatives, with the middle coordinate decreasing. The interval contains zero precisely in (8).

Given $p=T_g q(t)$ put $\ell_i=\log(q_i(w)/q_i(t))$. By (5) and local boundedness there is $K<\infty$ with $[F](x)\subset cx+[-K,K]$ everywhere. In (8), the common normalizer and the tilt cancel from the linear terms. Thus
\[
c|\lambda\ell_-+\rho\ell_+-\ell_0|\le 2K.
\]
The three terms inside the absolute value have the same weak sign, determined by $w-t$. In particular $|\log(w/t)|\le 2K/(c\lambda)$ uniformly.

Fix any real $u$ and $v>0$. For integers $j$ sufficiently large choose
\[
t_j=v e^{au-j\alpha}/\lambda,\qquad
g_{j,n}=u-(j+n)h,\quad n\in\mathbb Z.
\]
At fixed $j$ every $T_{g_{j,n}}q(t_j)$ has the \textbf{same} fit $q(w_j)$ by global invariance. The uniform bound allows us to take one subsequence with $\log(w_j/t_j)\to \omega$. Thus $w_j\to0$ and $(\ell_-,\ell_0,\ell_+)\to(\omega,0,\chi \omega)$ where $\chi=1$ if $m=0$ and $0$ otherwise. For each fixed $n$,
\[
\log Z_{g_{j,n}}(q(t_j))\longrightarrow z_n=\log(d+v e^{n\alpha}).
\]
Indeed $\lambda t_j e^{-ag_{j,n}}=v e^{n\alpha}$, $d-t_j\to d$ and $(r+\rho t_j)e^{bg_{j,n}}\to0$. The left and right log ratios tend respectively to $-\infty$ and $+\infty$, and the middle tends to $z_n>\log d$. Hence all three graphs in (8) agree with $[M]$ near the relevant arguments for large $j$. Add $(j+n)\alpha$ to the left argument and subtract $(j+n)\beta$ from the right. For each integer $k$ and $\varpi\in\{\alpha,\beta\}$ we have $[M](y+k\varpi)=[M](y)+ck\varpi$, including at jumps. The resulting changes in graph values cancel by $\lambda\alpha=\rho\beta$. Passing to the limit gives
\[
[M](z_n)\cap\big(\lambda[M](z_n+au+\omega)+\rho[M](z_n-bu+\chi \omega)\big)\ne\varnothing. \tag{9}
\]
For each fixed $n$ the translated arguments converge, and the corresponding graph values are bounded by local boundedness. A further subsequence of the three values therefore converges, and closedness preserves their membership and the linear equality. This further subsequence may depend on $n$. The displacement limit is already fixed before this extraction and is common to every $n$.

Write $x=\log v$ and $z_*=\log d$. Subtracting $n\alpha$ from all three arguments preserves the relation. Sending $n\to+\infty$ after that subtraction shows that (9) holds also at $x$ in place of $z_n$. Returning to the untranslated relation, as $n\to-\infty$, $z_n\downarrow z_*$ strictly, so the middle graph values tend to $M(z_*)$ even at a jump. We obtain
\[
M(z_*)\in\lambda[M](z_*+au+\omega)+\rho[M](z_*-bu+\chi \omega). \tag{10}
\]
For every $u,x$ there is therefore a common $\omega$ for (9) at $x$, at all $z_n$, and for (10). It could so far depend on both parameters.

\subsection{Positive mean}

Here $\chi=0$. Fix $u$ and put $\Phi_u(x)=M(x)-\rho M(x-bu)$. We claim $\Phi_u$ is nondecreasing. For each integer $n$ the map
\[
S_n(x)=z_n-n\alpha=\log(e^x+d e^{-n\alpha})
\]
is strictly increasing and exceeds $x$. Use (9) at $x$ and at $S_n(x)$ with the same $\omega$. For fixed $u,n$ exclude those $x$ for which one of $x,S_n(x),x-bu,S_n(x)-bu$ is a discontinuity of $M$. This set is countable because all four maps are strictly increasing. The middle and right graphs are then singletons at both comparison points. Consequently $\Phi_u(x)$ and $\Phi_u(S_n(x))$ belong respectively to $\lambda[M](x+au+\omega)$ and $\lambda[M](S_n(x)+au+\omega)$. The intervals are ordered. Right continuity extends $\Phi_u(x)\le \Phi_u(S_n(x))$ to every $x$.

The resulting inequality contains no displacement, so the displacement can vary between iterations. Iterating adds $d e^{-n\alpha}$ at each step in the exponential coordinate. For $y>x$, iterate just until reaching or passing $y$, then let $n\to+\infty$. The last point $y_n$ satisfies $0\le e^{y_n}-e^y<d e^{-n\alpha}$. Right continuity proves the claim. Thus for every $x<y$ and every $u$,
\[
M(y)-M(x)\ge\rho\{M(y-bu)-M(x-bu)\}. \tag{11}
\]
A flat interval would force every translate to be flat, contradicting $c>0$. Writing $\operatorname{jump}_M(y)=M(y)-M(y-)$ and letting $x\uparrow y$ in (11) gives $\operatorname{jump}_M(y)\ge\rho \operatorname{jump}_M(y-bu)$. Since $u$ ranges over all reals, a single positive jump would force a jump at every point, impossible for a monotone function. Hence $M$ is strictly increasing and continuous. Equation (10) now determines $\omega$ uniquely for each $u$, independently of $x$.

\subsection{A displacement independent of the base point}

Whenever (10) determines a unique $\omega$ for a given $u$, relation (9) at $x$ holds for every real $x$ with that same $\omega$. Outside a countable set the graphs are singletons. Subtracting the linear terms yields
\[
H(x)=c(\lambda+\rho\chi)\omega+
\lambda H(x+au+\omega)+\rho H(x-bu+\chi \omega).
\]
Integration over one $\alpha$-period gives $\omega=0$. With this value, the two translates of $H$ have the same $L^2$ norm over a period as $H$. The squared norm of their convex combination equals their weighted squared norms minus $\lambda\rho$ times the squared norm of their difference. Hence the translates agree almost everywhere with $H$, and right continuity gives equality everywhere. Thus $au$ and $bu$ are periods. For $m>0$ this holds for all $u$, proving constancy.

\subsection{Middle mean and possible ties}

Here $z_*=0$ and $\chi=1$. Define
\[
G_u(y)=\lambda M(y+au)+\rho M(y-bu),\qquad
I_u=\{y:M(0)\in[G_u](y)\}.
\]
Equation (10) says $\omega\in I_u$. The graph identity follows by taking left limits in the positive weighted sum. Since $G_u$ is nondecreasing, right-continuous and tends to opposite infinities, $I_u$ is a nonempty compact interval. In its interior $G_u=M(0)$, since any interior value lies between graph values at two other points of $I_u$. Suppose $H$ is nonconstant. Its group of periods is then a lattice with a least positive period $p_0$, since a dense group would imply constancy by right continuity.

Suppose $I_0=[\iota_-,\iota_+]$ has length $L>0$. Then $L\le p_0$, since otherwise two interior points a period apart would have the same value despite $M(y+p_0)=M(y)+cp_0$. We have $M=M(0)$ in the interior, $M<M(0)$ to the left of $\iota_-$ and $M>M(0)$ to the right of $\iota_+$. Set $u=L/(a+b)$ and $y_0=\iota_-+bu=\iota_+-au$. For $y<y_0$ the lower argument is below $\iota_-$ and the upper one below $\iota_+$, so $G_u(y)<M(0)$. For $y>y_0$, choose $y_0<y'<y$. Then $G_u(y-)\ge G_u(y')>M(0)$, since the upper argument at $y'$ exceeds $\iota_+$ and the lower exceeds $\iota_-$. Thus $I_u=\{y_0\}$. Section 4.3 gives a period $0<au<L\le p_0$, a contradiction.

Otherwise $I_0=\{0\}$. For $0<u<p_0/a$ no $I_u$ can be a singleton by Section 4.3. Throughout its interior $G_u=M(0)$, so both nondecreasing summands are individually constant there. Denote their unweighted values by $P_u,Q_u$. This pair is locally constant in $u$. Indeed a closed subinterval of positive length strictly inside $I_u$ keeps both arguments within their respective constant intervals under small changes of $u$. There the sum still equals $M(0)$, so the same pair applies to the perturbed parameter. By connectedness the pair is constant for $0<u<p_0/a$. But $I_u\subset[-au,bu]$, since outside those bounds both arguments lie strictly on the same side of zero. Thus $P_u\le M((a+b)u)$ and $Q_u\le M(0)$. Let $u\downarrow0$. By right continuity both constants are at most $M(0)$, and their weighted average is $M(0)$. Both must equal $M(0)$. This gives $M=M(0)$ throughout the nonempty open interval $\operatorname{int}(I_u)+au$, contrary to $I_0=\{0\}$. This proves constancy also when ties are allowed.

\subsection{Recovering the whole generator}

Fix any $p$ and write $w'=R(p)$. The same law minimizes at $p_k=T_{-kh}p$ for every $k$. As $k\to\infty$, $p_k$ concentrates on the left site, so $w'_-/p_{k,-}\to w'_-<U$ and the other two ratios tend to infinity. For large $k$, (5) with constant $H$ makes (8) exactly the KL stationarity condition, since $c>0$. Thus $w'=P(p_k)=P(p)$. Now \cite[Theorem 1]{H} gives (3) on the entire domain, including any intervals missed by the anchored tests. The converse follows from the projection identity. \qed

The distinction is already visible at $a=b=1$, $m=0$, $h=1$. The periodic witness of Section 3.1 with $\tau=1$ passes every integer anchored test. By Theorem 3 its unique selection must fail the global test at step one.

\subsection{Reweighting and changing the reference}

\par\smallskip\noindent \textbf{Encoding the constraint.} In the notation of \cite[p. 8]{TVV}, write $\mathcal F_\zeta=\{w\ge0:\sum_i\zeta_iw_i=1\}$ for the unit fibre of a positive weight. Set $\zeta_i=1+\varepsilon(s_i-m)$ with $0<\varepsilon<1/(a+m)$. Then $\zeta_i>0$ and, for $w\in\mathcal F_{\mathbf1}$,
\[
\sum_i\zeta_iw_i-1=\varepsilon(w\cdot s-m).
\]
Thus $\mathcal L$ is the positive part of $\mathcal F_{\mathbf1}\cap\mathcal F_\zeta$. The weight $\zeta$ encodes the constraint. The multiplier $e^{hs_i}$ in Theorem 3 acts on the reference while the constraint stays fixed.

\par\smallskip\noindent \textbf{The KL identity.} For every $p\in\Delta_3^\circ$ and $w\in\mathcal L$,
\[
D_{\mathrm{KL}}(w\Vert T_hp)-D_{\mathrm{KL}}(w\Vert p)
=\sum_i w_i\big(\log Z_h(p)-hs_i\big)
=\log Z_h(p)-hm.
\]
Hence a tilt preserves the entire ordering on the slice. If $h=\gamma(p)$, evaluating the constant at $w=P(p)$ gives $-D_{\mathrm{KL}}(P(p)\Vert p)$, recovering the projection identity. In Theorem 3 the step is fixed independently of $p$, and the invariance test compares only the selected fits.

\par\smallskip\noindent \textbf{An affine identity on one slice.} In the proof of \cite[Theorem A.8, pp. 32–33]{TVV}, equation (A.15) relates objectives before and after replacing a reference by its constrained minimizer. The theorem assumes conditions on quotient preorders for all tuples of positive weights. To isolate the role of that range of constraints, consider only the following analogue on one slice. For every positive probability vector $p$ with fit $r_p$, require constants $c_p>0$ and $b_p\in\mathbb R$ such that
\[
D_f(w\Vert r_p)=c_pD_f(w\Vert p)+b_p
\qquad(w\in\mathcal L).
\]
This condition alone does not imply the global test.

Take $s=(-1,0,1)$, $m=0$, $q(t)=(t/2,1-t,t/2)$ for $0<t<1$, and the Pearson generator $f(x)=(x-1)^2$. Direct expansion gives
\[
D_f(q(t)\Vert p)=A_pt^2-\frac{2t}{p_0}+\frac1{p_0}-1,
\qquad A_p=\frac1{4p_-}+\frac1{p_0}+\frac1{4p_+}.
\]
Since $A_p>1/p_0$, the unique minimum occurs at $t_p=1/(p_0A_p)\in(0,1)$. Write $r_p=q(t_p)$. This feasible law is its own unique fit because the divergence is nonnegative and vanishes only at equality. Thus $t_{r_p}=t_p$. Completing both squares yields
\[
\begin{aligned}
D_f(q(t)\Vert p)-D_f(r_p\Vert p)&=A_p(t-t_p)^2,\\
D_f(q(t)\Vert r_p)&=A_{r_p}(t-t_p)^2.
\end{aligned}
\]
The required coefficients are therefore $c_p=A_{r_p}/A_p>0$ and $b_p=-c_pD_f(r_p\Vert p)$.

For uniform $p$ we have $t_p=2/3$. The tilted reference is proportional to $(e^{-h},1,e^h)$, so
\[
t_{T_hp}=\left(1+\frac{e^h+e^{-h}}4\right)^{-1}
=\frac{2}{2+\cosh h}<\frac23\qquad(h\ne0).
\]
Thus the affine identity holds for every positive reference on this slice, yet the same uniform input witnesses failure at each nonzero step. The example concerns the single-slice identity alone. It makes no claim against I5 or the representation theorem of \cite{TVV}.

\section{A fixed measurable partition}

For a latent variable model, consider a constrained fit that can vary the masses of three cells while retaining the reference conditionals. Let $E_-,E_0,E_+$ partition a measurable space, let $s$ take the corresponding site values there, and choose fixed probability laws $\nu_i$ concentrated on $E_i$. Write $\Pi_p=\sum_i p_i\nu_i$. For a reference $\Pi$, define $d(T_g\Pi)/d\Pi=e^{gs}/\int e^{gs}\,d\Pi$. Thus $T_g\Pi_p=\Pi_{T_gp}$.

\par\smallskip\noindent \textbf{Proposition 4.} For each tested $\Pi_p$ assume the candidate laws are equivalent to $\Pi_p$, have mean $m$, and include $\Pi_w$ for every $w\in\mathcal L$. Suppose a minimizer $\widehat Q(\Pi_p)$ of $\int f(dQ/d\Pi_p)\,d\Pi_p$ exists in this family. If
\[
\widehat Q(T_g\Pi_q)(E_i)=q_i
\quad(i=-,0,+,\ q\in\mathcal L)
\]
for the tilts in Theorem 1 or an identifying subgroup in Theorem 2, then (3) holds.

\par\smallskip\noindent \textbf{Proof.} Write $\widehat q$ for the fitted masses. Conditional Jensen on each cell and comparison with $\Pi_w$ give
\[
D_f(\widehat q\Vert p)
\le \int f(d\widehat Q/d\Pi_p)\,d\Pi_p
\le D_f(w\Vert p)\qquad(w\in\mathcal L).
\]
An affine lower bound on $f$ makes the integral well defined even for candidates of infinite divergence. The last bound is finite since the competitor has constant density ratio $w_i/p_i$ on each cell. Thus the mass selection satisfies (1), and the stated observations give (2). Apply Theorem 1 or 2 as appropriate. \qed

\par\smallskip\noindent \textbf{What to compare.} Write $R_i(p)=\widehat Q(\Pi_p)(E_i)$ for the fitted cell masses. Since the fitted masses sum to one and have mean $m$, their middle mass uniquely determines the other two. The starting mixtures and the comparison values depend on the test.

\begin{itemize}
\item \textbf{Anchored tests (Proposition 4).} Start at each feasible mixture $\Pi_q$. For every tilt $g$ in the prescribed set, compare the fitted middle mass after tilting with the original anchor mass, requiring $R_0(T_gq)=q_0$. A single fixed tilt at all feasible anchors does not suffice (Section 2).
\item \textbf{Global test (Theorem 3).} Assume the hypotheses on the family and existence of a fit in Proposition 4 at every positive mixture, and suppose $R(q)=q$ for every feasible $q$. Fix one $h\ne0$. Compare the two fitted middle masses, requiring $R_0(T_hp)=R_0(p)$ for every $p\in\Delta_3^\circ$, including those outside the slice. The same Jensen argument gives (1) at every input, so Theorem 3 yields (3).
\end{itemize}

Both tests require exact equalities over the indicated sets. If a restricted variational family omits the conditional-preserving competitors, the second inequality in the proof may fail.

\section{Finite affine constraints}

Let $B\in\mathbb R^{\kappa\times n}$ contain the normalization row with target one, and suppose
\[
\mathcal F_B=\{q\in\Delta_n^\circ:Bq=\mathbf b\}
\]
contains $\bar q$. For $\theta\in\mathbb R^{\kappa}$ define
\[
(T_\theta p)_i=\frac{p_i\exp((B^\top\theta)_i)}
{\sum_j p_j\exp((B^\top\theta)_j)}.
\]
Assume for every $q\in\mathcal F_B$ and every $\theta$ in a dense subset of $\mathbb R^{\kappa}$ that the selected minimizer of $D_f(\cdot\Vert T_\theta q)$ on $\mathcal F_B$ is $q$. Only the inequalities
\[
D_f(q\Vert T_\theta q)\le D_f(w\Vert T_\theta q)
\qquad(w\in\mathcal F_B) \tag{12}
\]
will be used. They extend to all $\theta$ by continuity for fixed $q,w$. In particular, if $\log(p/q)\in\operatorname{im}B^\top$, then $q$ minimizes at $p$.

Write $B_I$ for the submatrix on three columns $I$. In each reduction below the restricted row space is spanned by $\mathbf1$ and a statistic $t$ with three distinct levels. Ordering the levels and subtracting the middle one puts the problem in the notation of Section 1 without changing the tilts.

\par\smallskip\noindent \textbf{Theorem 5 (isolated triple).} Suppose $\operatorname{rank} B_I=2$ and the row space of $B$ contains both the indicator $\mathbf1_I\in\mathbb R^n$ and a vector zero outside $I$ with three distinct values on $I$ (one may be zero). Then (3) holds.

\par\smallskip\noindent \textbf{Proof.} Write $\bar q_I$ for the subvector on $I$. Let $t$ be those three values, $\mu=\sum_{i\in I}\bar q_i$ and $m'=t\cdot\bar q_I/\mu$. With the exterior fixed at $\bar q$, feasibility on $I$ is exactly mass $\mu$ and normalized mean $m'$, by the rank assumption. The mean is interior. Choose any positive ternary laws $q',w'$ of this mean and set $p'_i\propto q'_i e^{gt_i}$ for arbitrary real $g$. Extend $\mu q',\mu w',\mu p'$ by the same exterior to obtain $q,w,p$. The log ratio $\log(p/q)$ is zero outside $I$ and affine in $t$ inside, hence belongs to the full row space. Apply (12), cancel the exterior and divide by $\mu$. This gives all ternary anchored inequalities, so Theorem 1 gives (3). \qed

\par\smallskip\noindent \textbf{Proposition 6 (feasible distribution on a triple).} Suppose $\operatorname{rank} B_I=2$ and a generator of $\ker B_I$ has no zero component. Suppose also that $Bq^\circ=\mathbf b$ for a nonnegative probability vector supported exactly on $I$. Then (3) holds.

\par\smallskip\noindent \textbf{Proof.} Choose $t$ completing the constant row to a basis of the restricted row space. If two levels coincided, the difference of their coordinate vectors would span the kernel and have a zero component. Thus the levels are distinct. A probability vector on $I$ extends by zero to a solution precisely when its $t$-mean is $m'=t\cdot q^\circ_I$, an interior mean.

Choose any positive ternary laws $q',w'$ with that mean and denote their zero extensions by $\tilde q,\tilde w$. For $0<\epsilon<1$ set
\[
q_\epsilon=(1-\epsilon)\tilde q+\epsilon\bar q,\qquad
w_\epsilon=(1-\epsilon)\tilde w+\epsilon\bar q.
\]
Both belong to $\mathcal F_B$. For any $g\in\mathbb R$ choose a fixed $\theta$ with $B_I^\top\theta=gt$. In (12) take these two candidates and reference $p_\epsilon=T_\theta q_\epsilon$. All terms outside $I$ cancel exactly before taking limits. The restricted reference converges to $p'_i=q'_i e^{gt_i}/\sum_{j\in I}q'_j e^{gt_j}$, since the exterior mass tends to zero and the tilt is fixed. All remaining ratios have positive finite limits. Continuity gives $D_f(q'\Vert p')\le D_f(w'\Vert p')$. Theorem 1 applies again. \qed

\par\smallskip\noindent \textbf{Example.} On $(0,0),(\pm1,0),(0,\pm1)$ prescribe both coordinate means to be zero. The uniform law is positive and the uniform law on the horizontal triple meets Proposition 6, with kernel generated in spatial order by $(1,-2,1)$. No affine function on the plane equals one on that triple and zero at both vertical endpoints, since its value at their midpoint would be zero. The same argument applies to the vertical triple. These are the only collinear triples, so Theorem 5 does not apply. Conversely, a constraint fixing the total mass of a triple at $1/2$ and its normalized mean at the middle level, with one exterior coordinate, meets Theorem 5 but admits no feasible law supported exactly on that triple. Every other triple includes the exterior coordinate and has rank three, so Proposition 6 applies to none.

\par\smallskip\noindent \textbf{Corollary 7 (one statistic).} For normalization and one mean, with a positive feasible law, three or more distinct levels imply (3) under the tests of this section.

\par\smallskip\noindent \textbf{Proof.} Select a minimum, a maximum and any intermediate level. The prescribed mean is strictly between the extremes. Giving the intermediate level a sufficiently small positive mass leaves a residual mean strictly between the extremes, so positive masses on both extremes complete the law. Distinctness makes every pair of columns independent. Proposition 6 applies, with $g$ the coefficient of the statistic row. \qed

For two levels the mean fixes both cell masses. Preserving the reference conditionals then gives a minimizing selection for every convex generator by conditional Jensen, and tilting leaves those conditionals unchanged. The results here use dense anchored vector tests. Theorem 3 concerns a scalar tilt on three sites. We do not derive an analogue for a single specified direction in a general affine problem. For several statistics, a necessary and sufficient condition for identification beyond the two reductions above remains to be determined.

\phantomsection
\section*{AI assistance}\addcontentsline{toc}{section}{AI assistance}
\small

OpenAI ChatGPT (GPT-6.3 Astra) developed the arguments and drafted and revised the manuscript. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro reviewed seven drafts. The first Claude report proposed the one-sided formulation, omitted intervals and the reduction and five-point example in Proposition 6. The second Claude report proposed the lattice criterion in Theorem 2, its consequences for fine lattices and the exceptional mean, and the tail increment argument. The third Claude report suggested stating the classification of global tests after Theorem 3 and clarifying several steps of its proof. The fifth Claude report suggested distinguishing the starting mixtures for the two tests in Section 5. The sixth Claude report suggested clarifying the induced priors and the comparison of fitted parameters in Section 4.6. The seventh Claude report suggested distinguishing the roles of Remark 4.8 and equation (5.19) of \cite{TVV} in Section 1. ChatGPT developed the finite interval test, the extension of Lemma 2.1 to rational spacings and the proof of Theorem 3. ChatGPT compared Axiom I5 of \cite{TVV} with Theorem 3 and developed the example in Section 4.6. ChatGPT verified the quadratic identities in Section 4.6 using SymPy. ChatGPT checked the numerical example by interval arithmetic and rechecked it with rational bounds. The endpoint scaling in Section 4 was informed by a related argument for approximate invariance developed from a Claude Opus 5.6 review.
\end{document}